\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage[margin=2.2cm]{geometry}
\usepackage{xcolor}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CF}{\mathrm{CF}}
\newcommand{\NCF}{\mathrm{NCF}}
\newcommand{\tr}{\operatorname{tr}}
\DeclareUrlCommand\leanid{\urlstyle{tt}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\etab}{\eta_{b}}
\newcommand{\etaa}{\eta_{a}}
\newcommand{\etac}{\eta_{c}}
\newcommand{\Lbits}{L_{\mathrm{bits}}}
\newcommand{\Jbits}{J_{\mathrm{bits}}}
\newcommand{\Lthree}{L_{3}}
\newcommand{\Sst}{S}
\newcommand{\YO}{\mathrm{YO}}
\newcommand{\KCBS}{\mathrm{KCBS}}
\newcommand{\Pw}{P_{\wedge}}
\newcommand{\Ps}{P_{\vee}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\PFourDOI}{\href{https://doi.org/10.5281/zenodo.23195026}{doi:10.5281/zenodo.23195026}}
\newcommand{\DataDOI}{\href{https://doi.org/10.5281/zenodo.23196178}{doi:10.5281/zenodo.23196178}}

\title{Products of contextuality scenarios:\\ where the product law holds and where entanglement breaks it}
\author{Igor Postanovsky\thanks{Independent researcher, Germany.
ORCID: \href{https://orcid.org/0009-0000-5338-7809}{0009-0000-5338-7809}.}}
\date{Version 1, 6 October 2026}

\begin{document}
\emergencystretch=3em 
\maketitle

\begin{abstract}
The noncontextual fraction of the product of two empirical models is the product of their noncontextual fractions
(Abramsky, Barbosa and Mansfield). We ask which parts of this product law survive when a product of contextuality
scenarios is realised quantumly and probed with all states, entangled ones included, and when noise is added.
Infimal quantities obey it: for quantum realisations of arbitrary scenarios the minimal contextual fraction over all
states satisfies $1-a=\prod_i(1-a_i)$, and under noise acting locally on the factors the state-independent noise threshold
of a product is the largest threshold of its factors; for Yu--Oh\,$\otimes$\,Yu--Oh,
$a(\eta)=1-(4/5+83\eta/40)^2$ up to $\eta=8/83$. Joint noise on the pair outcomes breaks the law: the threshold becomes
$64/289$. Supremal quantities do not obey it. Entangled states activate strong contextuality: for the regular
(KCBS-optimal) realisations of odd cycles this happens for KCBS\,$\otimes$\,KCBS, in exactly ten two-qutrit states with
noncontextual marginals; among planar singlets of $C_n\otimes C_n$ with odd $n\le15$ it happens only for $n=5$, and over all
two-qutrit states it does not happen for $C_5\otimes C_7$, $C_7\otimes C_7$ or $C_5\otimes C_9$; no two-qutrit state is strongly
contextual for Yu--Oh\,$\otimes$\,KCBS. We give exact noise thresholds of individual entangled states, including the window in which the
planar singlet of KCBS\,$\otimes$\,KCBS is Kochen--Specker contextual but Bell local, and we summarise from a companion
paper that entanglement strictly raises the all-state noise thresholds of products of cycles. The proofs consist of short
arguments, a Lean~4 formalisation of the product laws and activation criteria, and exact certificates with checking scripts;
we state which computations have been reproduced by an independent implementation.
\end{abstract}

\section{Introduction}\label{sec:intro}
The contextual fraction $\CF$ of an empirical model is the weight of its contextual part in an optimal decomposition into a
noncontextual and a contextual model; it is computed by a linear program and its complement $\NCF=1-\CF$ is the
noncontextual fraction \cite{AbramskyBarbosaMansfield2017}. For two models $e,e'$ on scenarios $S,S'$ the product model
$e\otimes e'$ on the product scenario satisfies \cite[Thm.~2]{AbramskyBarbosaMansfield2017}
\begin{equation}\label{eq:ABM}
\NCF(e\otimes e')=\NCF(e)\,\NCF(e'),\qquad\text{equivalently}\qquad 1-\CF(e\otimes e')=(1-\CF(e))(1-\CF(e')).
\end{equation}
When the factors are realised by quantum measurements, $e\otimes e'$ is the model of a \emph{product state}
$\rho\otimes\rho'$. A quantum realisation of the product scenario, however, can be probed with every state of the joint
system, entangled ones included, and the questions one asks about a single scenario---the smallest and the largest
contextual fraction over all states, and the noise level at which some or every state becomes noncontextual---have
counterparts for products. This paper asks which of them obey the product law~\eqref{eq:ABM}.

The answer is a dichotomy (Table~\ref{tab:dichotomy}). Quantities defined by an \emph{infimum} over states obey the product
law for all states, provided noise acts locally on the factors: the minimal contextual fraction $a$, the state-independent
noise threshold $\etaa$, and (known in essence) joint-measurability thresholds. Quantities defined by a \emph{supremum} over
states do not: entangled states can be strongly contextual although both factors are not, and entanglement makes products
strictly more robust to noise than either factor.

\begin{table}[t]
\centering
\caption{Which quantities of a product scenario obey the product law (regular realisations of cycles; noise local on the
factors unless stated otherwise).}
\label{tab:dichotomy}
\begin{tabular}{@{}lll@{}}
\toprule
quantity & product law & where \\
\midrule
$\NCF$ of product states & yes (known) & \cite[Thm.~2]{AbramskyBarbosaMansfield2017} \\
$a=\inf_\rho\CF$ over all states & yes & Theorem~\ref{thm:prodlaw} \\
$a(\eta)$, $\etaa$ under local noise & yes: $\etaa=\max_i\etaa(S_i)$ & Theorem~\ref{thm:prodlaw}, Corollary~\ref{cor:yoyo} \\
$\etaa$ under joint noise $\Jbits$ & no: $64/289>8/83$ & Proposition~\ref{prop:joint} \\
$\etac$, $\eta^{\mathrm{KS}}_{\mathrm{JM}}$ (joint measurability) & yes (known in essence) & Remark~\ref{rem:jm} \\
$b=\sup_\rho\CF$ & no: $b=1$ for KCBS\,$\otimes$\,KCBS & Theorem~\ref{thm:act} \\
$\eta^*(\rho)$ of a fixed entangled state & no rule from the factors & Section~\ref{sec:robust} \\
$\etab=\sup_\rho\eta^*(\rho)$ & no: strictly larger & Section~\ref{sec:etab}, \cite{Postanovsky2026P4} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Contributions.}
\begin{enumerate}
\item \emph{Product law for infimal quantities} (Section~\ref{sec:prodlaw}). For quantum realisations of any scenarios
$S_1,\dots,S_k$, $1-a=\prod_i(1-a_i)$ over all states of the joint system, and under local noise $a(\eta)=1-\prod_i(1-a_i(\eta))$
and $\etaa=\max_i\etaa(S_i)$ (Theorem~\ref{thm:prodlaw}). The part for product states is
\cite[Thm.~2]{AbramskyBarbosaMansfield2017}; the extension to all states rests on an operator form of the dual linear
program and is, to our knowledge, new. For Yu--Oh\,$\otimes$\,Yu--Oh the law is formalised in Lean
(Corollary~\ref{cor:yoyo}); joint noise breaks it (Proposition~\ref{prop:joint}).
\item \emph{Activation of strong contextuality} (Section~\ref{sec:act}). Among regular odd cycles with $n\le15$, strong
contextuality of $C_n\otimes C_n$ in some planar singlet occurs only for $n=5$; over all two-qutrit states, KCBS\,$\otimes$\,KCBS
is strongly contextual in exactly ten states, and $C_5\otimes C_7$, $C_7\otimes C_7$, $C_5\otimes C_9$ and
Yu--Oh\,$\otimes$\,KCBS in none (Theorems~\ref{thm:ten} and~\ref{thm:yokcbs}). For $C_n\otimes C_n$ with $9\le n\le15$ only
planar singlets are covered. On the antisymmetric subspace a simple lemma gives strong contextuality of
$S\otimes S$ whenever $\CF(I/d)>1-2/d$ (Theorem~\ref{thm:wedge}); its scope and its failure for different factors are mapped
by examples (Proposition~\ref{prop:wedgelimits}(c) is, to our knowledge, new). Proposition~\ref{prop:prob3} shows that
``a shared output of the common rays or a common forced class'' is not necessary for strong contextuality on $\wedge^2\C^3$;
a weaker form of the question is Problem~\ref{prob:h2p}.
\item \emph{Robustness of individual entangled states} (Section~\ref{sec:robust}): exact thresholds for the planar singlet of
KCBS\,$\otimes$\,KCBS and for antisymmetric Werner states of Yu--Oh\,$\otimes$\,Yu--Oh and $Z_{16}\otimes Z_{16}$, and the
Kochen--Specker-contextual but Bell-local window in four noise conventions.
\item \emph{Formal verification} (Section~\ref{sec:lean}). The product laws, the activation criteria and the Yu--Oh instance
are proved in Lean~4 with Mathlib (library release 1.3.0 \cite{SigmaStarLean}); all other exact values carry certificates
with checkers in the accompanying archive, and Section~\ref{sec:lean} lists which of them were reproduced independently.
\end{enumerate}
Most values in Sections~\ref{sec:act} and~\ref{sec:robust} are new values obtained by standard methods (linear programming,
exact certificates, exhaustive search modulo primes); we make no claim about the methods.

\paragraph{Related work.} 
In the sheaf-theoretic framework \cite{AbramskyBrandenburger2011} contextuality is the absence of a global section, with a
hierarchy from probabilistic to strong contextuality; All-vs-Nothing arguments are a cohomologically witnessed subclass of the
latter \cite{AbramskyEtAl2015}. The contextual fraction was introduced as a linear-programming measure in
\cite{AbramskyBarbosaMansfield2017}, which proves the multiplicativity~\eqref{eq:ABM} for products of two given models; the
same product is the monoidal structure of the resource theory of simulations \cite{AbramskyEtAl2019}, in which catalysis is
impossible \cite{Karvonen2021}; see also noncontextual wirings \cite{AmaralEtAl2018}. In the combinatorial framework the
Foulis--Randall product is the natural product of scenarios, Bell scenarios being products of single-party ones, and the
classical models of a product are the convex hull of products of classical models \cite[Prop.~4.3.1]{AcinEtAl2015}. These
works do not consider quantum realisations of a product scenario on entangled states, nor infima or suprema of $\CF$ over
states.

Contextuality of one party combined with correlations to another can reveal Bell nonlocality \cite{Cabello2010,LiuEtAl2016},
and any contextuality witness can be converted into a Bell inequality violated by a maximally entangled state
\cite{Cabello2021}. Yang \cite{Yang2026} exhibited bipartite scenarios, one factor being the KCBS pentagon, in which both
parties are locally noncontextual and every context admits a local model, yet no global noncontextual model exists. Our
activation results are of the same compositional type but concern strong contextuality of a product of two Kochen--Specker
(KS) scenarios. That no state of the Yu--Oh set alone is strongly contextual is known \cite{NieWangLiu2025} (logically
contextual states are studied in \cite{HeEtAl2026}); we show that this persists for Yu--Oh\,$\otimes$\,KCBS. For multiqubit
systems, entangled measurements are necessary for logical KS proofs \cite{WrightKunjwal2023}; here the measurements are
products and the entanglement sits in the state. Hybrid qubit--qutrit and two-qutrit studies relate KCBS violation to CHSH
violation or to concurrence \cite{NguyenEtAl2026,DikerGedik2022}, and the contextual fraction has been used to build an
entanglement monotone on Bell scenarios \cite{ChanConstantin2025}. The existence of a window of noise in which a state is KS
contextual but its Bell part is local is known as a phenomenon \cite{Cabello2010,Yang2026}; what we add are exact thresholds.

Bell nonlocality is not additive: tensor products of states can violate Bell inequalities although each factor does not
\cite{NavascuesVertesi2011,Palazuelos2012,CavalcantiEtAl2013}, nonlocality is activated in networks
\cite{CavalcantiEtAl2011}, and every entangled state displays hidden nonlocality \cite{MasanesLiangDoherty2008}. These
results fix the state and enlarge the set of measurements; our all-state quantities fix the product scenario---only products
of the factors' projectors are measured---and optimise over states. Viewed through \cite{AcinEtAl2015}, Bell nonlocality is
the extreme case of noncontextual factors, so the qualitative statement ``entanglement raises the threshold of a product''
is known in essence; the content of Section~\ref{sec:etab} is quantitative and concerns KS-contextual factors. Our factors
are the KCBS pentagon \cite{KlyachkoEtAl2008}, the $n$-cycle scenarios \cite{AraujoEtAl2013} and the Yu--Oh set
\cite{YuOh2012}, whose optimal state-independent inequalities are obtained by linear programming \cite{KleinmannEtAl2012};
see \cite{BudroniEtAl2022} for a review. Thresholds of joint measurability relate to steering \cite{UolaEtAl2015}, to robustness
measures \cite{HeinosaariMiyaderaZiman2016,DFK2019} and to tensor norms \cite{BluhmNechita2022}; multi-copy compatibility is
studied in \cite{TendickEtAl2025}. An independent open-source implementation of the contextual-fraction linear programs is
available \cite{Vallee2026}.

\paragraph{Place in a series.} Papers \cite{Postanovsky2026CF,Postanovsky2026Thr} treat single scenarios (the contextual
fraction over all states; exact noise thresholds of the Yu--Oh set). The companion paper \cite{Postanovsky2026P4} studies one
class of products, $C_m\otimes C_n$ of odd cycles, in detail; Section~\ref{sec:etab} only summarises its results. The present
paper is the general framework: what is multiplicative, what is not, and why.

\section{Setting}\label{sec:setting}
\paragraph{Scenarios and models.} A scenario $S$ consists of a finite set of measurements, a family of contexts (sets of
jointly performed measurements) and finite outcome sets; a global assignment $g$ fixes an outcome for every measurement, and
$g|_c$ denotes its restriction to a context $c$. An empirical model $e=(e_c)_c$ assigns to each context a probability
distribution on its joint outcomes. A \emph{noncontextual submodel} of $e$ is a nonnegative combination $\sum_g w_g\delta_{g}$
of global assignments whose restriction to every context is dominated by $e_c$; its mass is $\sum_gw_g$, and
\begin{equation}\label{eq:ncf}
\NCF(e)=\max\Big\{\sum_g w_g:\ w\ge0,\ \sum_g w_g\,[g|_c=s]\le e_c(s)\ \forall c,s\Big\},\qquad \CF(e)=1-\NCF(e).
\end{equation}
The model is \emph{strongly contextual} ($\ast$) if $\NCF(e)=0$, i.e.\ no global assignment is consistent with the support
of $e$ \cite{AbramskyBrandenburger2011}. The dual of~\eqref{eq:ncf} is
\begin{equation}\label{eq:dual}
\NCF(e)=\min\Big\{\langle y,e\rangle:\ y\ge0,\ \sum_c y(c,g|_c)\ge1\ \forall g\Big\};
\end{equation}
a feasible $y$ is a \emph{covering} dual vector. Replacing $y$ by $\min(y,1)$ keeps feasibility and does not increase
$\langle y,e\rangle$, so the minimum can be taken over the compact polytope $Y_1$ of coverings with $y\le1$.

A \emph{quantum realisation} assigns to every context $c$ a POVM $(E_{c,s})_s$ on a Hilbert space $H$ (projective in the
noiseless case), and to every state $\rho$ the model $e_\rho(c,s)=\tr(\rho E_{c,s})$. For a covering $y$ put
$W_y=\sum_{c,s}y(c,s)E_{c,s}$; then $\langle y,e_\rho\rangle=\tr(\rho W_y)$. We use KS scenarios given by sets of rays in
$\C^d$: the KCBS pentagon $C_5$ and the odd $n$-cycles $C_n$ in $\R^3$, the Yu--Oh set of $13$ rays ($\YO$), the
$16$-ray set $Z_{16}$, and further sets named where they occur. \emph{All statements about cycles refer to the regular
(KCBS-optimal) realisation}, in which neighbouring rays make equal angles; some values depend on the realisation and not
only on the orthogonality graph \cite{Postanovsky2026P4}.

\paragraph{Example: the pentagon in bits.} The KCBS scenario has five rays $v_0,\dots,v_4\in\R^3$ with $v_i\perp v_{i+1}$
(indices modulo $5$) and the five edge contexts $\{v_i,v_{i+1}\}$. In the bit encoding a context has the four outcomes
$(s_i,s_{i+1})\in\{0,1\}^2$, where $s_i=1$ means that the projector $P_i=v_iv_i^T$ clicks; the outcome $11$ has probability
$0$ in every quantum model, because $P_iP_{i+1}=0$. A global assignment is a map $s:\{0,\dots,4\}\to\{0,1\}$; it is
\emph{noncontextual for the KS constraints} if it never assigns $1$ to two neighbours. The noisy model under $\Lbits$ gives every
outcome, including $11$, the weight $\eta/4$. In the three-outcome encoding the outcomes of a context are ``$v_i$'',
``$v_{i+1}$'' and ``neither'', i.e.\ the rank-one projectors $P_i$, $P_{i+1}$ and $I-P_i-P_{i+1}$; the two encodings have the
same noiseless models but different noisy ones, which is why the noise label matters (Table~\ref{tab:noise}). For the product
$C_5\otimes C_5$ a context is a pair of edges and has $16$ bit outcomes, of which $7$ are impossible.

\paragraph{Graded status and thresholds.} For a realised scenario put
\[
a=\inf_\rho\CF(e_\rho),\qquad b=\sup_\rho\CF(e_\rho),
\]
and write $S\models\ast[a,b]$ (graded status) \cite{Postanovsky2026CF}. For a noise family $N_\eta$, $0\le\eta\le1$ ($N_0=\mathrm{id}$),
let $\eta^*(\rho)=\inf\{\eta:\CF(N_\eta e_\rho)=0\}$ be the threshold of the state $\rho$,
\[
\etaa=\sup\{\eta:\ \CF(N_\eta e_\rho)>0\ \text{for every}\ \rho\},\qquad \etab=\sup_\rho\eta^*(\rho),
\]
the state-independent and the all-state threshold; $a(\eta)$ and $b(\eta)$ are $a$ and $b$ of the noisy models. We
define $\etaa$ as a supremum: with this convention the product law $\etaa=\max_i\etaa(S_i)$ of Theorem~\ref{thm:prodlaw}
holds without attainment assumptions.

\paragraph{Products and their two encodings.} The product $S\otimes T$ has the contexts $c\times c'$ and the joint outcomes
$(s,s')$. A global assignment of $S\otimes T$ is a pair $(g,g')$ (Lean: \leanid{Scenario.prod},
\leanid{Scenario.prodGlobalEquiv}, \leanid{Scenario.prod_hasGlobalSection_iff}). A quantum realisation of $S\otimes T$ on
$H\otimes H'$ uses the effects $E_{c,s}\otimes E'_{c',s'}$, and every state of $H\otimes H'$ gives a model. A second
encoding works with tables of local assignments (\leanid{ProductBridge.prodLocEquiv}); both encodings have the same sets of
noncontextual masses for arbitrary models (\leanid{ProductBridge.ncfWeights_prod_eq_ncMass}), so every statement below is
independent of the encoding.

\paragraph{Noise conventions.} Outcomes of a cycle context $\{v_i,v_{i+1}\}$ are encoded by two bits (the outcome $11$ is
impossible but receives noise); Yu--Oh contexts are encoded by the bits of their rays. We use four noise models
(Table~\ref{tab:noise}); the label of the model is part of every statement.
\begin{itemize}
\item $\Lbits$ (main convention): on each factor, the outcome distribution of every context is mixed with the uniform
distribution on all bit strings with weight $\eta$; on a product, $N_\eta\otimes N_\eta$ acts on the pair outcomes. This
is the local measurement noise of \cite{Postanovsky2026Thr} (called model~A there) applied to each factor.
\item $\Lthree$: local depolarisation $D_\eta\otimes D_\eta$ of the state, $D_\eta(\rho)=(1-\eta)\rho+\eta\tr(\rho)I/3$,
equivalently local noise on the three outcomes of a qutrit context.
\item $\Sst$: white noise on the state, $\rho\mapsto(1-\eta)\rho+\eta I/9$ for two qutrits.
\item $\Jbits$: joint noise on the pair outcomes, $(1-\eta)e+\eta\,2^{-(|c|+|c'|)}$ on the bit strings of $c\times c'$.
\end{itemize}
Noise of type $\Lbits$ maps a no-signalling model to a no-signalling model (Lean:
\leanid{NoSignallingNoise.noisyModel_noSignalling}, \leanid{NoSignallingNoise.noisyQuantum_noSignalling}); it is local on
the factors, and so are $\Lthree$ and, trivially, the absence of noise. $\Sst$ and $\Jbits$ are not local on the factors.

\begin{remark}[state noise and state-independent sets]\label{rem:statenoise}
For Yu--Oh\,$\otimes$\,Yu--Oh, under any noise acting as a channel on states (white noise $I/9$ on the state, or
depolarising effects), $\CF(\rho)\ge9/25$ for every state of $\C^9$, so there is no threshold; meaningful noise models for
state-independent KS sets act on the measurements, locally ($\Lbits$, Corollary~\ref{cor:yoyo}) or jointly ($\Jbits$,
Proposition~\ref{prop:joint}). The reason is that a covering $y\otimes y$ with $W_{y\otimes y}=(16/25)I_9$ bounds the
noncontextual mass of every state, and a state channel only changes the state.
\end{remark}

\paragraph{Two tools.} The following facts are used for individual states and all-state thresholds; both are known in
essence (linear-programming duality and an eigenvalue bound \cite{AbramskyBarbosaMansfield2017}).

\begin{lemma}[exchange]\label{lem:exchange}
Let a KS scenario be realised by projectors $P_r$ and let noise $\Lbits$ act on it, $N_\eta e=(1-\eta)e+\eta u$ with the
uniform model $u$. Let $\pi$ be a noncontextuality inequality in homogeneous form: $\pi\cdot e\le0$ for every noncontextual
model $e$ (a violation is $\pi\cdot e>0$), and $\pi\cdot u<0$. Put $M_\pi=\sum_{c,s}\pi(c,s)E_{c,s}$, so that
$\langle\pi,e_\rho\rangle=\tr(M_\pi\rho)$ for every state. Writing $\pi(c,0)$ for the coefficient of the outcome of $c$ in
which no ray clicks, $M_\pi=\sum_c\sum_{r\in c}\bigl(\pi(c,1_r)-\pi(c,0)\bigr)P_r+\bigl(\sum_c\pi(c,0)\bigr)I$; in particular
$M_\pi=\sum_c\sum_{r\in c}\pi(c,1_r)P_r$ if $\pi(c,0)=0$ for all $c$. (Shifting $\pi(c,\cdot)$ by $\pi(c,0)$ changes $\pi\cdot e$
by the constant $-\sum_c\pi(c,0)$ on all normalised models, so it preserves the homogeneous form only if
$\sum_c\pi(c,0)=0$.) Then
\[
\eta^*(\rho)=\sup_\pi\frac{\tr(M_\pi\rho)}{\tr(M_\pi\rho)-\pi\cdot u}\quad(\tr(M_\pi\rho)>0),\qquad
\etab=\sup_\pi\frac{\lmax(M_\pi)}{\lmax(M_\pi)-\pi\cdot u},
\]
and a state is critical (attains $\etab$) iff it lies in the top eigenspace of $M_\pi$ for an optimal $\pi$.
\end{lemma}
\begin{proof}[Sketch]
For fixed $\pi$, $\langle\pi,N_\eta e_\rho\rangle=(1-\eta)\tr(M_\pi\rho)+\eta\,\pi\cdot u$ is affine in $\eta$ and changes sign
at the stated value; by duality a noisy model is contextual iff some $\pi$ is violated. Maximising over $\rho$ for fixed $\pi$
replaces $\tr(M_\pi\rho)$ by $\lmax(M_\pi)$, since the expression is increasing in $\tr(M_\pi\rho)$.
\end{proof}

\begin{lemma}[real reduction]\label{lem:real}
For scenarios with real rays, $\eta^*(\rho)=\eta^*(\mathrm{Re}\,\rho)=\eta^*(\bar\rho)$, and $\etab$ is attained on real pure
states; if all critical real density matrices are pure, every critical state is real up to a global phase.
\end{lemma}
This is elementary: $\tr(P\bar\rho)=\tr(P\rho)$ for real $P$, and $\eta^*$ is quasi-convex in $\rho$.

\section{The product law for infimal quantities}\label{sec:prodlaw}
\begin{theorem}[product law for all states]\label{thm:prodlaw}
Let $S_1,\dots,S_k$ be scenarios with quantum realisations on $H_1,\dots,H_k$, and let $a_i$ be the minimal contextual
fraction of $S_i$ over all states of $H_i$. For the product scenario realised on $H_1\otimes\dots\otimes H_k$, the minimal
contextual fraction over all states (entangled and mixed included) is
\[
1-a=\prod_{i=1}^k(1-a_i),\qquad 1-a_i=\min_{y\in Y_1(S_i)}\lmax(W_{y}).
\]
Under any noise that acts locally on the factors, $a(\eta)=1-\prod_i(1-a_i(\eta))$, and $\etaa=\max_i\etaa(S_i)$.
\end{theorem}
The equality on product states, $\NCF(e_{\rho_1}\otimes e_{\rho_2})=\NCF(e_{\rho_1})\NCF(e_{\rho_2})$, is
\cite[Thm.~2]{AbramskyBarbosaMansfield2017}. What is new, to our knowledge, is that no entangled state does better than the
best product state, which requires an argument on the operator side.

\begin{proof}
\emph{Minimax.} By~\eqref{eq:dual}, $\NCF(e_\rho)=\min_{y\in Y_1}\tr(\rho W_y)$. The function $(\rho,y)\mapsto\tr(\rho W_y)$
is bilinear and continuous on the product of two compact convex sets, so by the minimax theorem
\[
1-a=\max_\rho\min_{y\in Y_1}\tr(\rho W_y)=\min_{y\in Y_1}\max_\rho\tr(\rho W_y)=\min_{y\in Y_1}\lmax(W_y),
\]
and both optima are attained. \emph{Lower bound.} Let $\rho_i$ attain $1-a_i$. By the product-model inequality
(Lean: \leanid{StatusArithmetic.mul_mem_ncMass_prod}, \leanid{ProductBridge.ncf_mul_le_ncf_tensor}),
$\NCF(e_{\rho_1\otimes\dots\otimes\rho_k})\ge\prod_i\NCF(e_{\rho_i})=\prod_i(1-a_i)$. \emph{Upper bound.} Let $y_i$ attain
$\lmax(W_{y_i})=1-a_i$. The product $y=y_1\otimes\dots\otimes y_k$ is a covering of the product scenario, since for a global
assignment $(g_1,\dots,g_k)$ the covering sum factorises into $\prod_i\sum_{c_i}y_i(c_i,g_i|_{c_i})\ge1$
(\leanid{StatusArithmetic.prodDual_cover}), and $W_y=W_{y_1}\otimes\dots\otimes W_{y_k}$. Since $0\preceq W_{y_i}\preceq(1-a_i)I$,
$W_y\preceq\prod_i(1-a_i)\,I$, hence $\NCF(e_\rho)\le\tr(\rho W_y)\le\prod_i(1-a_i)$ for every state $\rho$
(\leanid{StatusArithmetic.ncMass_le_prod_of_certificates}). \emph{Noise.} Noise local on the factors maps each factor's
effects to effects $E^\eta_{c,s}\succeq0$ of a POVM realisation of the same scenario, with the same contexts and the same
outcome sets (under $\Lbits$ the impossible cycle outcome $11$ simply receives the nonzero effect $\eta I/4$), and the noisy product model is the
model of the product of the noisy realisations; the argument above applies verbatim and gives $a(\eta)$. Finally $a(\eta)>0$
iff $a_i(\eta)>0$ for some $i$, so $\{\eta:a(\eta)>0\}=\bigcup_i\{\eta:a_i(\eta)>0\}$ and the suprema satisfy
$\etaa=\max_i\etaa(S_i)$.
\end{proof}

\paragraph{Instances.}
Under $\Lbits$ (binary convention) the minimum over all states of a single scenario is attained at $I/d$ for every $\eta$ via a
scalar covering; for the Mermin--Peres square $a(\eta)=1-3\eta$ ($\etaa=1/3$), for the Yu--Oh set $a(\eta)=1/5-83\eta/40$
($\etaa=8/83$), and the KCBS pentagon has $a=0$. Theorem~\ref{thm:prodlaw} then gives, for example, $a(\eta)=1-9\eta^2$ on
$[0,1/3]$ for Mermin--Peres\,$\otimes$\,Mermin--Peres, and $\etaa=\max(1/3,8/83)=1/3$ for Mermin--Peres\,$\otimes$\,Yu--Oh, for
every state of the joint system. The scalar form of the factor certificates is convenient but not needed: the theorem only uses
$W_{y_i}\preceq(1-a_i)I$.

\begin{remark}[scalar certificates]\label{rem:scalar}
An optimal $y$ is scalar at the maximally mixed state ($W_y=(1-a)I$) iff $I/d$ minimises $\CF$. A tight scalar
certificate at $I/d$ alone is not enough: for a 17-ray subset of Peres-24, $\CF(I/4)\ge1/4$ but $a=0$. If the realisation has
a group of relabellings acting absolutely irreducibly on $H$ and the noise commutes with it, averaging an optimal $y$ over the
group gives a scalar $W_y$, so $I/d$ minimises $\CF$ for every invariant noise, including joint noise on products; for
products of $B_3$-symmetric qutrit sets the state-independent thresholds then reduce to one linear program at $I/9$.
\end{remark}

\begin{corollary}[Yu--Oh\,$\otimes$\,Yu--Oh under local noise]\label{cor:yoyo}
For the Yu--Oh set with noise $\Lbits$ of strength $\eta$, $a_1(\eta)=1/5-83\eta/40$ on $[0,8/83]$ \cite{Postanovsky2026Thr}.
For Yu--Oh\,$\otimes$\,Yu--Oh with noise $\Lbits$ of strengths $\eta_1,\eta_2\in[0,8/83]$ on the two factors, the maximal
noncontextual fraction over all states of $\C^9$ is $(4/5+83\eta_1/40)(4/5+83\eta_2/40)$, attained at $I/9$. In particular
$a(\eta)=1-(4/5+83\eta/40)^2$ on $[0,8/83]$, $a(\eta)=0$ beyond, and $\etaa=8/83$.
\end{corollary}
\begin{proof}
The Yu--Oh certificate satisfies $\sum yE^\eta=(4/5+83\eta/40)I_3$ (scalar operator certificate); Theorem~\ref{thm:prodlaw}
applies. Lean: \leanid{ProductNoise.yuOhProd_ncMass_le}, \leanid{ProductNoise.yuOhProd_ncf_isGreatest},
\leanid{ProductNoise.yuOhProd_threshold_isLeast}, \leanid{ProductNoise.yuOhProd_allContextual_iff} (equal noise) and
\leanid{ProductNoise.yuOhProd}$_2$\leanid{_ncMass_le}, \leanid{ProductNoise.yuOhProd}$_2$\leanid{_ncf_isGreatest} (different noise on the factors).
\end{proof}
The single-party value $8/83$ is known in essence: it follows from the optimal state-independent violation of
\cite{KleinmannEtAl2012}.

\begin{proposition}[Yu--Oh\,$\otimes$\,KCBS]\label{prop:yokcbs}
For Yu--Oh\,$\otimes$\,KCBS over all states of $\C^3\otimes\C^3$, $a=\inf\CF=1/5$, attained at $I/9$; the law
$1-a=(1-a_1)(1-a_2)$ holds with $a_1=1/5$, $a_2=0$.
\end{proposition}
This is a direct consequence of Theorem~\ref{thm:prodlaw}; it does not depend on the realisation of the pentagon, since
$a_{\KCBS}=0$ for every realisation.

\begin{remark}[entangled minimisers]\label{rem:argmin}
The minimiser in Corollary~\ref{cor:yoyo} is not unique and need not be a product state. The minimum $a(0)=9/25$ of
Yu--Oh\,$\otimes$\,Yu--Oh is also attained at the entangled isotropic state $(7/10)I/9+(3/10)\ket{\phi^+}\bra{\phi^+}$
(an exact noncontextual submodel of mass $16/25$, found by exact computation; optimal submodels are not unique), and at the symmetric Werner state $\Ps/6$:
$\CF(\Ps/6)=9/25$, so the minimum of $\CF$ over states supported on $\mathrm{Sym}^2\C^3$ equals the global minimum.
\end{remark}

\begin{remark}[joint measurability]\label{rem:jm}
Under noise local on the factors (such as $\Lbits$ or $\Lthree$), the joint-measurability threshold of a product is the larger of
the factors' thresholds, $\etac(S_1\otimes S_2)=\max(\etac(S_1),\etac(S_2))$, and likewise for the KS-consistent
joint-measurability threshold $\eta^{\mathrm{KS}}_{\mathrm{JM}}$; with unequal factor noises the compatible region is
$[\etac(S_1),1]\times[\etac(S_2),1]$. Under joint noise only ``$\ge\max$'' holds in general. This is known in essence
\cite{HeinosaariMiyaderaZiman2016,DFK2019,TendickEtAl2025}: a parent POVM of the product is the product of parent POVMs, and
conversely the marginal of a parent of the product, taken on one factor, is a parent of that factor.
\end{remark}

\begin{proposition}[sectors]\label{prop:sector}
(a) If relabellings of a scenario are realised by unitaries $U_g$, the noise commutes with them, and $V$ is a
$U_g$-invariant subspace on which the representation is irreducible over $\C$, then the infimum of
$\CF(N_\eta e_\rho)$ over states supported on $V$ equals $\CF(N_\eta e(P_V/\dim V))$ for every $\eta$, and
$\etaa(D(V))=\eta^*(P_V/\dim V)$. Irreducibility cannot be dropped (Remark~\ref{rem:umbrella}).\\
(b) For Yu--Oh\,$\otimes$\,Yu--Oh under $\Lbits$, the infimum over states supported on $\wedge^2\C^3$ of $\eta^*(\rho)$ is
attained at the antisymmetric Werner state: $\etaa(\wedge^2)=\eta^*(\Pw/3)=(1300012399-3\sqrt{165903865623271257})/438238099\approx0.178153$
(Proposition~\ref{prop:werner}).
\end{proposition}
\begin{proof}
(a) $\CF$ is convex in the model and invariant under relabellings, and the twirl over the group maps every state of $D(V)$
to $P_V/\dim V$ by Schur's lemma. (b) The relabellings of the Yu--Oh set act irreducibly on $\wedge^2\C^3$; apply (a).
\end{proof}

\begin{proposition}[joint noise breaks the law]\label{prop:joint}
For Yu--Oh\,$\otimes$\,Yu--Oh under joint noise $\Jbits$ (uniform on the pair outcomes), over all states of $\C^3\otimes\C^3$,
\[
\etaa^{J}=64/289=(8/17)^2>8/83,
\]
attained at $I/9$. Below it every state is contextual: a rational inequality $y$ on the pair outcomes has the scalar
operator $\sum_{c,c',s,s'}y(c,c',s,s')\,B_{c,s}\otimes B_{c',s'}=(64/289)I_9$, where $B_{c,s}$ are the noiseless effects of the
Yu--Oh contexts, and $y\cdot u_J=-225/289$ on the uniform model, so that $y\cdot e_\eta(\rho)=(64-289\eta)/289>0$ for
$\eta<64/289$ and every state $\rho$. Moreover
\[
a^J(\eta)=\begin{cases}9/25-2907\eta/1600,&0\le\eta\le128/731,\\ 1/5-289\eta/320,&128/731\le\eta\le64/289,\\ 0,&\eta\ge64/289,\end{cases}
\]
with the minimum at $I/9$ for all $\eta$ and scalar dual witnesses $(16/25)I_9$ and $(4/5)I_9$.
\end{proposition}
Under local noise the law would give $a(\eta)=1-(4/5+83\eta/40)^2$ and the threshold $8/83$
(Corollary~\ref{cor:yoyo}); under $\Jbits$ the curve is piecewise linear with a break and the threshold is larger. The
reduction to one linear program at $I/9$ uses the symmetry argument of Remark~\ref{rem:scalar}.

\begin{remark}[dependence on the noise model]\label{rem:noisedep}
The rule $\eta^*(a\otimes b)=\max(\eta^*_S(a),\eta^*_T(b))$ for product states, the noisy analogue of~\eqref{eq:ABM}, holds
for noise local on the factors (it is known in essence \cite[Thm.~2]{AbramskyBarbosaMansfield2017}). For $C_5\otimes C_5$
and the product $\psi_K\otimes\psi_K$ of two KCBS-optimal states $\psi_K$ under $\Jbits$ it fails:
$\eta^*(\psi_K\otimes\psi_K)\ge9/25>\etab(C_5)=(40-12\sqrt5)/55$, with a rational certificate, and numerically
$\eta^*(\psi_K\otimes\psi_K)=0.3602272$ (\cite{Postanovsky2026P4}, section ``Dependence on the noise model''). For a single
factor $\Jbits$ and $\Lbits$ coincide, so $\etab(C_5)$ is the same in both conventions and the comparison is meaningful.
\end{remark}

\section{Activation of strong contextuality}\label{sec:act}
For a single KCBS pentagon no state is strongly contextual: $C_5\models\ast[0,2\sqrt5-4]$ with $2\sqrt5-4<1$
(Lean: \leanid{StarActivation.kcbs_star_activation}). The product law~\eqref{eq:ABM} would therefore bound $b$ of a product
of two pentagons away from $1$ on product states; entangled states remove this bound.

\begin{theorem}[$\ast$-activation of KCBS\,$\otimes$\,KCBS]\label{thm:act}
Let $\psi_{e_1}=(e_2\otimes e_3-e_3\otimes e_2)/\sqrt2$ be the planar singlet orthogonal to the symmetry axis $e_1$ of the
regular pentagon. Then KCBS\,$\otimes$\,KCBS is strongly contextual in $\psi_{e_1}$, so $\sup\CF=1$ is attained on the
product; both marginals of $\psi_{e_1}$ are noncontextual ($\CF=0$). Without the local exclusivity constraints (the Bell view,
an arbitrary outcome per context on each side) the same support admits a deterministic local model, so the effect is not
strong Bell nonlocality; the Bell part is nonetheless nonlocal, $\CF_{\mathrm{Bell}}(\psi_{e_1})\ge(7-3\sqrt5)/2$.
\end{theorem}
\begin{proof}
Lean: \leanid{StarActivation.kcbsPair_singlet_stronglyContextual}, \leanid{StarActivation.kcbsPair_cf_isGreatest},
\leanid{StarActivation.kcbs_star_activation}, \leanid{StarActivation.singlet_marginal_cf_eq_zero},
\leanid{StatusArithmetic.kcbs_singlet_ncMass_le_zero}; the Bell view: \leanid{StatusArithmetic.bell_supported_strategy}
(a deterministic strategy on the support) and \leanid{StarActivation.bellWitness_cover} (a covering set of $33$ events,
$23$ of probability $0$ and $10$ of probability $(3\sqrt5-5)/20$, giving $\NCF_{\mathrm{Bell}}\le(3\sqrt5-5)/2$).
\end{proof}

The mechanism is a support-class law. Suppose the model of the product vanishes exactly on ``coincident'' events, where the
coincidence is described by maps $\kappa_1,\kappa_2$ from the outcomes of $S_1$, $S_2$ to a set $K$ of classes (for the
planar singlet $\psi_a$, an event $(x,y)$ has probability $\propto|\det(a,x,y)|^2$, which vanishes iff the projections of $x$
and $y$ to $a^\perp$ are parallel). Let the class set of a global assignment be the set of classes of its outputs.

\begin{theorem}[class criterion]\label{thm:classes}
(a) For a nonnegative model of $S_1\otimes S_2$ that is zero on the coincident and positive on the non-coincident events,
$\NCF=0$ iff the class sets of any two global assignments of $S_1$ and $S_2$ intersect.\\
(b) If every noncontextual assignment of $S_i$ meets at least $k_i$ classes and $k_1+k_2>|K|$, the model is strongly
contextual; the same holds for rank-two states with the class data of the plane.
\end{theorem}
\begin{proof}
Lean: \leanid{ActivationCriterion.ncMass_le_zero_iff_classes_meet}, \leanid{ActivationCriterion.classes_meet_of_card_lt},
\leanid{ActivationCriterion.rank_two_ncMass_le_zero_of_card_lt}.
\end{proof}
For the regular pentagon and the axis $e_1$ every noncontextual assignment meets at least three of the five classes
(\leanid{ActivationCriterion.kcbs_classesMet_three}), and $3+3>5$; this is the proof of Theorem~\ref{thm:act} in the language of
classes.
For the symmetric axis of the regular $n$-cycle the minimal number $k(n)$ of classes met is $3,3,3,5,5,5$ for $n=5,\dots,15$
(by exact computation, checker \texttt{cycle\_pairs\_planar\_singlets}), so $2k(n)>n$ only for $n=5$ and the counting
argument does not extend. Theorem~\ref{thm:ten}(a) shows that no planar singlet activates for $7\le n\le15$; over all states,
non-activation is proved only for the pairs in Theorem~\ref{thm:ten}(c).

\begin{theorem}[which cycles activate]\label{thm:ten}
(a) For odd $n\le15$ and the regular $n$-cycle rays in $\C^3$, $C_n\otimes C_n$ is strongly contextual in some planar singlet
$\psi_a$ (amplitude $\det(a,x,y)$) iff $n=5$; for $n=5$ the symmetry axis $a=e_1$ is the unique such axis.\\
(b) Over all states of $\C^3\otimes\C^3$ (any Schmidt rank, mixed states included), KCBS\,$\otimes$\,KCBS is strongly
contextual exactly for the $10$ states $(1\otimes g)\psi_{e_1}$, $g\in D_5$; they form one $D_5$-orbit and have Schmidt rank
$2$.\\
(c) $C_m\otimes C_n$ has no strongly contextual state of $\C^3\otimes\C^3$ for $(m,n)=(5,7)$, $(7,7)$, $(5,9)$.
\end{theorem}
\begin{proof}[Proof and certificates]
(a) Exact computation in $\Z[\zeta_{4n}]$ and via ring homomorphisms to $\F_p$ (a nonzero residue modulo $p$ certifies a
nonzero algebraic number). (b), (c) The support of $e_\rho$ depends only on the range of $\rho$, and enlarging the range can
only enlarge the support; hence it suffices to classify subspaces, and strong contextuality of a mixed state forces it on every
pure state in its range. The classification is an exhaustive ``flat'' search over zero patterns: branches are pruned only when
a quantity is nonzero modulo a prime, and every zero that survives is confirmed exactly (in $\Z[\phi]$ for $n=5$, in
$\Z[2\cos2\pi/7]$ for $n=7$). For $n=5$ the search returns exactly the ten states; for $(5,7)$, $(7,7)$, $(5,9)$ it returns none,
while the control $(5,5)$ finds the known states. The certificate is the complete search itself; the checkers rerun it
(Appendix~\ref{app:scripts}). Two independent implementations (different primes and coordinates) agree.
\end{proof}

\begin{theorem}[Yu--Oh\,$\otimes$\,KCBS]\label{thm:yokcbs}
Yu--Oh\,$\otimes$\,KCBS has no strongly contextual state: no $M\ne0$ in $\C^{3\times3}$ has a zero set
$\{(u,v):u^TMv=0\}$ meeting all $264$ noncontextual section pairs; hence $b<1$.
\end{theorem}
\begin{proof}[Proof and certificate]
A pure state $\psi=\sum M_{ij}e_i\otimes e_j$ gives the event $(u,v)$ the probability $|u^TMv|^2$; strong contextuality means
that every noncontextual section pair hits a zero. The rays lie in a number field with an unramified prime of degree one over
$11$; reduction modulo this prime preserves zeros, so it suffices to show that no $M\in\mathbb P^8(\F_{11})$ has the required
zero set. The complete enumeration of $\mathbb P^8(\F_{11})$ leaves $3\,787\,620$ candidates in $16\,114$ orbits under a group
of order $480$; each is refuted by a complete search for admissible zero sets $F\subseteq Z(\bar M)$, pruned as soon as the rank
modulo $1009$ reaches $9$ (see (iii)). Mixed states reduce to pure ones as in Theorem~\ref{thm:ten}. Since $\CF$ is continuous on
the compact set of states, its maximum is attained, so the absence of a state with $\CF=1$ gives $b<1$.

The search is its own certificate and is verified by rerunning it (checker \texttt{yoxkcbs\_no\_star}, about five minutes); the
reduction step uses only that zeros are preserved modulo the chosen prime and that a rank computed modulo a prime cannot exceed
the rank over the field.

In more detail: (i) The conditions $u^TMv=0$, $(u,v)\in F$, are linear with
coefficients in $K=\Q(\sqrt5,s)$, $s^2=(\sqrt5-1)/2$, so if a complex solution exists, one exists over $K$. (ii) The map
$\sqrt5\mapsto7$, $s\mapsto5$ defines a prime of degree one over $11$, unramified in $K$ (after rescaling the KCBS rays by a
diagonal matrix the whole problem is already defined over $\Q(\sqrt5)$, so $s$ is not essential); scaling a solution to a primitive
vector and reducing gives $\bar M\ne0$ in $\mathbb P^8(\F_{11})$ with every zero preserved, so $\bar M$ also meets all $264$
pairs. (iii) For a true solution, its zero set $F\subseteq Z(\bar M)$ meets all pairs and has rank at most $8$ over $K$. For each
candidate $\bar M$ a flat search looks for such $F$ inside $Z(\bar M)$, pruning when the rank modulo $q=1009$ (a second ring map)
reaches $9$. Here $q=1009$ has a prime $\mathfrak q$ of degree one in $K$ (e.g.\ $\sqrt5\mapsto244$, $s\mapsto226$, since
$244^2\equiv5$ and $226^2\equiv(244-1)/2\pmod{1009}$), and the ray coordinates are $\mathfrak q$-integral, so there is a ring homomorphism from the $\mathfrak q$-integral elements of $K$ onto $\F_{1009}$ (in
particular on $O_K$); since minors map to minors under it, the rank modulo $q$ is at most the rank over $K$, and the pruning is
sound. All
$16\,114$ orbit representatives (under signed permutations and the $D_5$ symmetry, both checked exactly over $K$) are refuted.
\end{proof}

\begin{proposition}[bounds for $b$]\label{prop:yokcbsb}
For Yu--Oh\,$\otimes$\,KCBS over all states of $\C^3\otimes\C^3$, $\NCF(\rho)\ge2^{-20}/9$ for every $\rho$, hence
\[
1-\lambda^*\le b\le1-1/9437184,
\]
where $\lambda^*$ is the root in $[0,3/10000]$ of an irreducible polynomial $f_{10}$ of degree $10$ (the smallest eigenvalue
of $Y^*$ for a $0/1$ covering vertex $y^*$ with $18$ events) and $1-\lambda^*=0.99971359481614743751922729385\ldots$ The minimal
eigenvector $\psi_*$ of $Y^*$ has $\NCF(\psi_*)=\lambda^*$ exactly and is a strict local minimum of $\NCF$ among real states.
Numerically $b=1-\lambda^*$; global equality is not proved.
\end{proposition}
The lower bound is an explicit state; the upper bound is an exact integer branch and bound over $\mathbb{RP}^8$ (three faces,
two halves each, $61.7$ million cells). For the Yu--Oh set alone the analogous statement (no strongly contextual state) is
known \cite{NieWangLiu2025}.

\paragraph{Antisymmetric states.} A state supported on $\wedge^2\C^d$ gives probability $0$ to every coincident event $(x,x)$.
For a clique scenario (contexts are orthonormal sets of rays, outcome $=$ the ray that clicks), call two noncontextual
assignments $g,g'$ \emph{output-sharing} if some ray is output by both, and say $S$ has a \emph{shared output} if every two
noncontextual assignments are output-sharing.

\begin{theorem}[antisymmetric sector]\label{thm:wedge}
(a) ($d=3$) For a nonnegative model of $S\otimes S$ vanishing on the coincident and positive on the realisable
non-coincident events (for instance the antisymmetric Werner state for generic rays), $\NCF=0$ iff $S$ has a shared output.
If $0<\CF(I/3)$, then $S\otimes S$ is strongly contextual in every state supported on $\wedge^2\C^3$.\\
(b) (any $d$) If $\CF(I/d)>1-2/d$, then $S\otimes S$ is strongly contextual in every state supported on $\wedge^2\C^d$.
\end{theorem}
\begin{proof}
(a) Lean: \leanid{AntisymActivation.ncMass_le_zero_iff_sharedOutput}, \leanid{AntisymActivation.antisymm_ncMass_le_zero_of_cf_pos}
(the chain $\CF(I/3)>0\Rightarrow$ no proper $3$-colouring $\Rightarrow$ shared output $\Rightarrow\NCF=0$), with
\leanid{AntisymActivation.sharedOutput_iff_not_colourable_of_generic}. (b) Let $g,g'$ be noncontextual assignments with
disjoint sets $I,J$ of output rays. In $I/d$ every ray of a context has probability $1/d$, so $(\mathbf 1_I+\mathbf 1_J)/d$ is
a noncontextual submodel of $I/d$ of mass $2/d$ and $\CF(I/d)\le1-2/d$. Hence $\CF(I/d)>1-2/d$ forces a shared output, and a
state on $\wedge^2\C^d$ excludes every pair $(g,g')$ through a coincident event.
\end{proof}
Part~(b) with ``$a$'' read as $\CF(I/d)$ is, to our knowledge, new; the natural strengthening to $\CF(I/d)>1-3/d$ is open
(Section~\ref{sec:open}). For $d=3$ the instances Yu--Oh, $Z_{16}$ and the Hesse configuration are in Lean
(\leanid{ActivationCriterion.yo_antisymm_ncMass_le_zero}, \leanid{AntisymActivation.z16_antisymm_ncMass_le_zero}).

\begin{proposition}[limits of Theorem~\ref{thm:wedge}]\label{prop:wedgelimits}
(a) Different factors. Yu--Oh and $Z_{16}$ both have $\CF(I/3)>0$, yet Yu--Oh\,$\otimes$\,$Z_{16}$ is not strongly contextual on
$\wedge^2\C^3$: $330$ of $1464$ section pairs have disjoint outputs, and the antisymmetric Werner state has maximal
noncontextual mass $47/270$, so $\CF(\Pw/3)=223/270$ (the same for all $24$ signed-permutation alignments).\\
(b) The converse fails. For $H_{21}$-$16$ and $P_{33}$-$22$, $\CF(I/3)=0$, but each has a shared output, so $S\otimes S$ is
strongly contextual in every state on $\wedge^2\C^3$: $a_\wedge=b_\wedge=\CF(\Pw/3)=1$. The set $Z_{23}$ also has a shared
output, so the same conclusion holds for $Z_{23}\otimes Z_{23}$ (here we make no claim about $\CF(I/3)$).\\
(c) Common rays do not decide. Let $A$ be the Peres-33 set minus the ray $r=(0,0,1)$ and $B$ its rotation by $45^\circ$ about
$r$, minus $r$. Every noncontextual section of $A$ and of $B$ outputs the pair label $r$, so $A\otimes B$ is strongly
contextual on $\wedge^2\C^3$, yet no subset of the $12$ common rays $A\cap B$ has a shared output.
\end{proposition}

Theorem~\ref{thm:wedge} and Proposition~\ref{prop:wedgelimits}(c) exhibit two sufficient mechanisms for strong
contextuality of $S_1\otimes S_2$ on $\wedge^2\C^3$: a shared output of the common rays, and a pair label output by every
noncontextual section of both factors. It is natural to ask whether strong contextuality always reduces to one of them.
For finite sets $S_1,S_2\subset\C^3$ (clique scenarios) and a noncontextual section $g$ of $S_i$, let $O(g)$ be its set of
\emph{output classes}: the rays output by $g$ and, for every maximal pair context $\{x,y\}$ in which neither ray is output, the
pair label $x\times y$. A class is \emph{forced} in $S_i$ if it lies in $O(g)$ for every noncontextual section $g$ of $S_i$.
Classes are rays up to a scalar factor: a pair label $x\times y$ that is a ray of the set is the same class as that ray.
For a subset $T\subseteq S_i$ the contexts are the maximal sets of pairwise orthogonal rays of $T$; $g|_T$ denotes the
restriction of a section $g$ to $T$, and $O_T(h)$ the output classes of a noncontextual section $h$ of $T$. For a set that is
not a clique scenario of its own (such as $T$ or $A\cap B$ above), ``shared output'' and ``disjoint outputs'' refer to the output
classes $O_T$.
On a family of $568$ cases (Yu--Oh, $Z_{16}$, $H_{21}$-$16$, Hesse-21, $pp$-17, $pp$-22, $Z_{23}$ and punctured Peres-33 sets,
aligned by signed permutations and $45^\circ$ axis rotations), strong contextuality of $S_1\otimes S_2$ on $\wedge^2\C^3$
coincides with ``the common rays $S_1\cap S_2$ have a shared output, or $S_1$ and $S_2$ have a common forced class''
(as in Proposition~\ref{prop:wedgelimits}(c)): $23$ cases are strongly contextual, $21$ by common rays and $2$ only by a forced
class. Beyond this family the two conditions differ.

\begin{proposition}[the common-ray criterion is not necessary]\label{prop:prob3}
Let $S_1=P_{33}\setminus\{(0,1,1)\}$, where $P_{33}$ is the Peres-33 set, and $S_2=RS_1$, where $R$ is the rotation by $\pi$
about $u=(\sqrt2,1,1)$, $Rw=2u\langle u,w\rangle/|u|^2-w$. Then:\\
(a) $|S_1|=|S_2|=32$, and each set has $16$ noncontextual sections (both are colourable);\\
(b) every pair of noncontextual sections $(g_1,g_2)$ of $S_1$ and $S_2$ ($256$ pairs) has $|O(g_1)\cap O(g_2)|\ge2$, so
$S_1\otimes S_2$ is strongly contextual in every state supported on $\wedge^2\C^3$;\\
(c) the $11$ common rays $T=S_1\cap S_2$ have $76$ noncontextual sections, two of which have disjoint outputs, and no nonempty
subset of $T$ has a shared output;\\
(d) the only forced class of $S_1$ is $(0,1,1)$ and the only forced class of $S_2$ is $(1,0,0)$.\\
Hence $S_1\otimes S_2$ is strongly contextual on $\wedge^2\C^3$, although the common rays have no shared output and the two sets
have no common forced class.
\end{proposition}
\begin{proof}
$R$ is orthogonal with entries in $\Q(\sqrt2)$, $R^2=1$, and $R$ exchanges $(1,0,0)$ and $(0,1,1)$; all computations are exact over
$\Q(\sqrt2)$. (b) For the antisymmetric Werner state $\Pw/3$ and rank-one outcomes $x$, $y$ the probability of $(x,y)$ is
$(1-|\langle x,y\rangle|^2)/6$, which vanishes iff $x\parallel y$, while an outcome of rank two (a one-ray context with its ray not
output) gives positive probability against any outcome. Hence a pair $(g_1,g_2)$ is excluded iff $O(g_1)\cap O(g_2)\ne\emptyset$;
a state $\rho$ supported on $\wedge^2\C^3$ satisfies $\rho\le c\,\Pw$, so it excludes at least these pairs. (c) If $g$ is a noncontextual
section of $S$ and $T'\subseteq S$, then $g|_{T'}$ is a noncontextual section of $T'$ and its output classes lie in $O(g)$;
so a shared output of a subset of $T$ would give one of $T$; all $2047$ nonempty subsets are also checked directly. (a), (b)
and (d) are finite enumerations. The checker \texttt{problem3/}\allowbreak\texttt{verify\_ce.py} recomputes all of them and
the certificate \texttt{cert\_ce.json} (the sections, one common class for each of the $256$ pairs, and the two sections of
$T$ with disjoint outputs), and compares it with the archived reference \texttt{cert\_ce.ref.json}.
\end{proof}
In this example the restrictions of the sections to $T$ still meet: $O_T(g_1|_T)\cap O_T(g_2|_T)\ne\emptyset$ for all
$256$ pairs. The weaker form of the
question therefore remains open (Problem~\ref{prob:h2p}).

\begin{remark}[no dichotomy; irreducibility]\label{rem:umbrella}
For the umbrella $9$-cycle $C_9$ in $\R^3$ with pair contexts, the minimum of $\CF$ over states on $\wedge^2\C^3$ is
$a_\wedge=0.150995440185\ldots$, the root of $289x^3+24432x^2-29319x+3869$ in $\Q(\cos(\pi/9))$; $C_9$ has no shared output, so
the values of $a_\wedge$ are not restricted to $\{0,1\}$. For umbrella $n$-cycles the Werner state gives $\CF(\Pw/3)=(5\sqrt5-11)/4$
($n=5$) and a root of $27x^3-270x^2-129x+29$ ($n=7$, $\approx0.16724$), while $a_\wedge=0$ for $n=5,7$. Since
$a_\wedge(C_9)$ is not attained at $\Pw/3$, the irreducibility assumption of Proposition~\ref{prop:sector}(a) cannot be
dropped.
\end{remark}

\begin{proposition}[Yu--Oh\,$\otimes$\,Yu--Oh: sectors]\label{prop:yosym}
Yu--Oh\,$\otimes$\,Yu--Oh is strongly contextual on the symmetric pure state $(e_2e_2-e_3e_3)/\sqrt2$, the planar singlet
twisted by the Yu--Oh symmetry $e_2\leftrightarrow e_3$. Hence the symmetric sector has graded status $\ast[9/25,1]$, with the
minimum at $\Ps/6$ (Remark~\ref{rem:argmin}). The antisymmetric sector is strongly contextual in every state
(\leanid{ActivationCriterion.yo_antisymm_ncMass_le_zero}).
\end{proposition}

\begin{proposition}[contextual fractions outside the law]\label{prop:outside}
By exact computation (checkers in Appendix~\ref{app:scripts}):\\
(a) Yu--Oh\,$\otimes$\,Yu--Oh in $\ket{\phi^+}$ ($d=3$, no noise): the support admits exactly $24$ global sections $(g,g)$, $g$ a
KS colouring, so the state is not strongly contextual (unlike KCBS\,$\otimes$\,KCBS in $\psi_{e_1}$), and $\CF=8/9$.\\
(b) $C_5\otimes C_7$ in the planar singlet $(e_2e_3-e_3e_2)/\sqrt2$, no noise: $\CF=0.6482302806811064\ldots$, an algebraic number
of degree $12$ generating $\Q(\cos2\pi/35)$; the optimal dual witness is a rational noncontextuality inequality $\sum yp\ge1$
with $y\in\{1/2,1\}$ on $35$ events.\\
(c) For the $17$-ray subset $S$ of Peres-24 with $\CF(I/4)=1/4$, $S\otimes S$ in the Werner state $\Pw/6$ has $\NCF=1/4$, i.e.\
$\CF(\Pw/6)=3/4$. Over states supported on $\wedge^2\C^4$, $\inf\CF=1/2$ and $\sup\CF=1$: status $\ast[1/2,1]$ on $\wedge^2$, with
the Werner state strictly inside.
\end{proposition}
In (a), $8/9=1-(1-2/3)^2$ coincides with the value the product law would give for $b(0)=2/3$ of Yu--Oh; in (b) and (c)
there is no such relation. Note that the 17 rays have $a=0$ (Remark~\ref{rem:scalar}); the value $1/4$ in (c) is
$\CF(I/4)$.

\section{Robustness of individual entangled states}\label{sec:robust}
The thresholds in this section are thresholds of \emph{states}, not of scenarios: $\eta^*(\rho)\le\etab$ for every $\rho$,
and the critical states of the all-state threshold are different (Section~\ref{sec:etab}).

\begin{proposition}[planar singlet of KCBS\,$\otimes$\,KCBS]\label{prop:singlet}
For KCBS\,$\otimes$\,KCBS in the planar singlet $\psi_{e_1}$ with noise $\Lbits$ on each factor,
$\CF(e_\eta)>0$ iff $\eta<\eta^*$, where $\eta^*$ is the smaller root of
\[
(63+16\sqrt5)\eta^2-(160+8\sqrt5)\eta+(56-8\sqrt5),
\]
$\eta^*=0.2485455032796\ldots$, with minimal polynomial $2689x^4-18880x^3+33616x^2-18560x+2816$. Moreover
$\CF(e_\eta)=\max(0,L_1,L_2,L_3,L_4)$ for four quadratics in $\eta$ over $\Q(\sqrt5)$ with breaks at
$\approx0.190463$, $0.230432$, $0.237277$; the first is $L_1=1-(25/8+3\sqrt5/4)\eta+(15/16+3\sqrt5/4)\eta^2$.
\end{proposition}
The certificate consists of four dual witnesses (one per piece) and exact noncontextual decompositions over $\Q(\sqrt5)$; the
order of the break points is checked in floating point with margins $\ge0.005$. The best single KCBS state loses
contextuality at $(40-12\sqrt5)/55=0.23940$ \cite{Postanovsky2026CF} (cf.\ \cite{AraujoEtAl2013}), so the activated pair is slightly more robust than a
single pentagon. The singlet is, however, not a critical state of the product: the all-state threshold of $C_5\otimes C_5$
is larger (Section~\ref{sec:etab}).

\begin{proposition}[antisymmetric Werner states]\label{prop:werner}
Under $\Lbits$ on both factors:\\
(a) Yu--Oh\,$\otimes$\,Yu--Oh on $\Pw/3$ is contextual iff $\eta<\eta^*$, where
\[\eta^*=(1300012399-3\sqrt{165903865623271257})/438238099=0.178153045134\ldots\]
is the smaller root of $438238099t^2-2600024798t+449293312$.\\
(b) $\eta^*>8/83$ strictly (ratio $\approx1.848$); since $\eta^*$ is irrational while $a=1/5$ and $8/83$ are rational, no
rational function $f$ with rational coefficients gives $\eta^*=f(a,\eta_{\mathrm{single}})$.\\
(c) $Z_{16}\otimes Z_{16}$ on $\Pw/3$ is contextual iff $\eta<\eta^*_{Z}$, $\eta^*_{Z}=0.165491730467375\ldots$, the smaller root of
an irreducible quadratic with coefficients of order $10^{57}$; thus $\eta^*_Z<331/2000<\eta^*(\text{Yu--Oh}\otimes\text{Yu--Oh})$:
the activation threshold of the Werner pair is lower for $Z_{16}$.
\end{proposition}
The certificates are a symmetric dual on $6400$ events checked on all $2^{26}$ assignment pairs and an exact noncontextual
decomposition in $\Q(\sqrt N)$ ($96$ orbits) for (a), and an orbit-reduced dual with a rational noncontextual model at
$331/2000$ for (c). By Proposition~\ref{prop:sector}(b) the value in (a) is also the state-independent threshold of the
antisymmetric sector.

\paragraph{The Kochen--Specker-contextual but Bell-local window.} For the planar singlet of KCBS\,$\otimes$\,KCBS the Bell
part (the same statistics without the local exclusivity constraints) becomes local before the KS-contextuality disappears.
The window exists in every noise convention, but its position depends strongly on the convention (Table~\ref{tab:noise}).

\begin{proposition}[Bell and KS thresholds of the planar singlet]\label{prop:window}
(a) Convention $\Sst$ (white noise $I/9$ on the state, three-outcome contexts): the Bell part is local iff
$\eta\ge\eta^*_{\mathrm{Bell}}=(441-144\sqrt5)/1121=9(49-16\sqrt5)/1121\approx0.1061607594$; the decisive inequality is a
coarse-grained CH inequality on the inputs $A_2,A_3/B_0,B_1$. The KS model is contextual iff
$\eta<\eta^*_{\mathrm{KS}}=9(15-2\sqrt5)/205=(135-18\sqrt5)/205\approx0.4621989093$ (minimal polynomial $205x^2-270x+81$), with a
dual taking values $0,1/2,1$ on $25$ events and an exact noncontextual decomposition at $\eta^*$ on $33$ section pairs.\\
(b) Convention $\Lthree$ (local depolarisation $D_\eta\otimes D_\eta$): $\eta^*_{\mathrm{Bell}}\in[1-(4/5)^{1/4},\,1-(4/5)^{1/4}+3\cdot10^{-7}]$
($\approx0.0542584$) and $\eta^*_{\mathrm{KS}}\in[r,r+3\cdot10^{-7}]$, $r\approx0.2387248$ the root of $145x^4-660x^3+990x^2-540x+81$.\\
(c) In bits: under $\Lbits$ the Bell threshold is $\approx0.0543457$ and under $\Jbits$ it is $(76-24\sqrt5)/181$; for these
two only the lower sides are certified, the upper sides are numerical.
\end{proposition}
Hence the window $[\eta^*_{\mathrm{Bell}},\eta^*_{\mathrm{KS}})$, in which the singlet is KS contextual but its Bell part is
local, is rigorous in the conventions $\Sst$ and $\Lthree$ and numerical (lower Bell side certified) in $\Lbits$ and $\Jbits$.
Equality of the $\Lthree$ thresholds with the stated algebraic numbers is numerical only.

\begin{table}[t]
\centering
\caption{Planar singlet of KCBS\,$\otimes$\,KCBS: KS and Bell thresholds in four noise conventions.
``num.'' marks numerical values (not certified); brackets have width $3\cdot10^{-7}$.}
\label{tab:noise}
\small
\begin{tabular}{@{}lllp{0.27\textwidth}@{}}
\toprule
convention & $\eta^*_{\mathrm{KS}}$ & $\eta^*_{\mathrm{Bell}}$ & status \\
\midrule
$\Lbits$ (local, bits) & $0.2485455$ (Prop.~\ref{prop:singlet}) & $0.0543457$ & KS exact; Bell lower side exact, upper num. \\
$\Lthree$ (local, states) & $[r,r+3\cdot10^{-7}]$, $r\approx0.2387248$ & $[1-(4/5)^{1/4},+3\cdot10^{-7}]$ & certified brackets; closed form num. \\
$\Sst$ (state, $I/9$) & $(135-18\sqrt5)/205$ & $(441-144\sqrt5)/1121$ & exact \\
$\Jbits$ (joint, bits) & $0.48174$ (num.) & $(76-24\sqrt5)/181$ & Bell lower side exact; KS num. \\
\bottomrule
\end{tabular}
\end{table}

\section{Entanglement raises all-state thresholds (overview)}\label{sec:etab}
This section summarises results of the companion paper \cite{Postanovsky2026P4}; no proofs or certificates are repeated,
and no statement here is new to the present paper.

By Remark~\ref{rem:noisedep}, product states of $C_m\otimes C_n$ under $\Lbits$ have thresholds at most
$\max(\etab(C_m),\etab(C_n))$, where for a single regular cycle $\etab(C_5)=(40-12\sqrt5)/55=0.2394034$
\cite{Postanovsky2026CF} (cf.\ \cite{AraujoEtAl2013}) and $\etab(C_7)=0.2026369$ (\cite{Postanovsky2026P4}, section on the
single cycle). Entangled states exceed this bound. For the three smallest products the all-state threshold is strictly
larger than that of either factor, with exact lower certificates: $\etab(C_5\otimes C_5)\ge\Phi=0.2656077704573\ldots$ (the
smallest positive root of an explicit octic), $\etab(C_5\otimes C_7)\ge0.263436329644408$ and
$\etab(C_7\otimes C_7)\ge0.261271588089001$, i.e.\ gains of $0.0262$, $0.0240$ and $0.0586$ over the larger factor
threshold (\cite{Postanovsky2026P4}, section on the exact face of KCBS\,$\times$\,KCBS and exact brackets). The phenomenon
persists for larger cycles: $\etab(C_m\otimes C_n)>\max(\etab(C_m),\etab(C_n))$ for all odd $m,n\ge9$ (main theorem of
\cite{Postanovsky2026P4}).

On the upper side, for $C_5\otimes C_5$ the all-state threshold lies in the bracket $[\Phi,0.3695627]$
(\cite{Postanovsky2026P4}, section on upper bounds for all states). Whether it equals $\Phi$ is an open question, which
\cite{Postanovsky2026P4} reduces to a finite condition on the facets of the noncontextual polytope.

Why the supremum is not multiplicative is visible in the critical states. By Lemma~\ref{lem:exchange} a critical state lies
in the top eigenspace of an optimal operator $M_\pi$; for $C_5\otimes C_5$ these are (numerically) real maximally entangled
states of Schmidt rank two on the faces $v_j^\perp\otimes v_k^\perp$, not the planar singlet of Theorem~\ref{thm:act}, whose
threshold $0.2485455$ (Proposition~\ref{prop:singlet}) lies strictly between $\etab(C_5)$ and $\etab(C_5\otimes C_5)$. The
contrast with Section~\ref{sec:prodlaw} is structural: an infimum over states is controlled by one operator certificate that
factorises (Theorem~\ref{thm:prodlaw}), whereas a supremum is controlled by the top eigenvectors of non-factorising operators,
which are entangled. All of this refers to $\Lbits$ and the regular realisation; under $\Jbits$ already product states
violate the maximum rule (Remark~\ref{rem:noisedep}).

\section{Formal verification}\label{sec:lean}
The general laws and activation criteria are proved in Lean~4 with Mathlib in the library SigmaStar, release~1.3.0
\cite{SigmaStarLean}; all declarations listed in Table~\ref{tab:lean} are in that release and use only the standard axioms
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The tactics \texttt{sorry}, \texttt{native\_decide} and
\texttt{bv\_decide} are not used. Lean proves statements about given finite data (rays, contexts, certificates) and about
arbitrary scenarios where stated; it does not search.

\begin{table}[h]
\centering
\small
\caption{Lean declarations used in this paper (namespace \texttt{SigmaStar}; release 1.3.0).}
\label{tab:lean}
\begin{tabular}{@{}p{0.27\textwidth}p{0.66\textwidth}@{}}
\toprule
statement & declarations \\
\midrule
Thm.~\ref{thm:prodlaw}, ``$\le$'' and product states &
\leanid{StatusArithmetic.ncMass_le_prod_of_certificates}, \leanid{StatusArithmetic.prodDual_cover},
\leanid{StatusArithmetic.mul_mem_ncMass_prod}, \leanid{ProductBridge.ncf_mul_le_ncf_tensor} \\
Cor.~\ref{cor:yoyo} (T132) & \leanid{ProductNoise.yuOhProd_ncMass_le}, \leanid{ProductNoise.yuOhProd_ncf_isGreatest},
\leanid{ProductNoise.yuOhProd_threshold_isLeast}, \leanid{ProductNoise.yuOhProd_allContextual_iff},
\leanid{ProductNoise.yuOhProd}$_2$\leanid{_ncMass_le}, \leanid{ProductNoise.yuOhProd}$_2$\leanid{_ncf_isGreatest} \\
Thm.~\ref{thm:act} (T121, T122) & \leanid{StarActivation.kcbs_star_activation},
\leanid{StarActivation.kcbsPair_singlet_stronglyContextual}, \leanid{StarActivation.kcbsPair_cf_isGreatest},
\leanid{StarActivation.singlet_marginal_cf_eq_zero}, \leanid{StatusArithmetic.kcbs_singlet_ncMass_le_zero},
\leanid{StatusArithmetic.bell_supported_strategy}, \leanid{StarActivation.bellWitness_cover} \\
Thm.~\ref{thm:classes} (T123) & \leanid{ActivationCriterion.ncMass_le_zero_iff_classes_meet},
\leanid{ActivationCriterion.classes_meet_of_card_lt}, \leanid{ActivationCriterion.rank_two_ncMass_le_zero_of_card_lt},
\leanid{ActivationCriterion.kcbs_classesMet_three} \\
Thm.~\ref{thm:wedge}(a), Prop.~\ref{prop:yosym} (T123, T126) & \leanid{AntisymActivation.antisymm_ncMass_le_zero_of_cf_pos},
\leanid{AntisymActivation.ncMass_le_zero_iff_sharedOutput},
\leanid{AntisymActivation.sharedOutput_iff_not_colourable_of_generic}, \leanid{AntisymActivation.z16_antisymm_ncMass_le_zero},
\leanid{ActivationCriterion.yo_antisymm_ncMass_le_zero} \\
Section~\ref{sec:setting} (T133) & \leanid{Scenario.prod}, \leanid{Scenario.prodGlobalEquiv},
\leanid{Scenario.prod_hasGlobalSection_iff}, \leanid{ProductBridge.prodLocEquiv}, \leanid{ProductBridge.ncfWeights_prod_eq_ncMass},
\leanid{NoSignallingNoise.noisyModel_noSignalling}, \leanid{NoSignallingNoise.noisyQuantum_noSignalling} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What is outside Lean.} The minimax step of Theorem~\ref{thm:prodlaw} (a written proof, checked independently),
Lemmas~\ref{lem:exchange} and~\ref{lem:real}, Proposition~\ref{prop:sector}, Remark~\ref{rem:jm} and Theorem~\ref{thm:wedge}(b)
are written proofs. All numerical values of Sections~\ref{sec:prodlaw}--\ref{sec:robust} other than Corollary~\ref{cor:yoyo}
are certified by exact certificates or exhaustive exact searches, checked by the scripts of Appendix~\ref{app:scripts}; the
searches of Theorems~\ref{thm:ten} and~\ref{thm:yokcbs} are their own certificates and are verified by rerunning them.
Section~\ref{sec:etab} cites \cite{Postanovsky2026P4}.

\paragraph{Independent reproduction.} Rerunning a checker does not guard against an error shared by the certificate and its
checker. We therefore record which results were also reproduced by a second implementation written without access to the
first (own construction of the scenario, own linear programs, searches or exact checks).
\begin{itemize}
\item \emph{Reproduced independently:} the proof of Theorem~\ref{thm:prodlaw} (checked step by step) and its instances
(Corollary~\ref{cor:yoyo}, Proposition~\ref{prop:yokcbs}, Mermin--Peres); Remarks~\ref{rem:statenoise}, \ref{rem:scalar},
\ref{rem:argmin} (the isotropic state, exact primal and dual; $\Ps/6$), \ref{rem:jm} and~\ref{rem:noisedep};
Propositions~\ref{prop:sector}(b) and~\ref{prop:joint}; the numbers $k(n)$; Theorem~\ref{thm:ten}(a)--(c);
Theorem~\ref{thm:wedge}(b); Proposition~\ref{prop:wedgelimits}(a)--(c) (in (b), the shared outputs of the three sets and
$\CF(I/3)=0$ for $H_{21}$-$16$ and $P_{33}$-$22$);
Propositions~\ref{prop:yosym}, \ref{prop:outside}, \ref{prop:singlet}, \ref{prop:werner} and~\ref{prop:window}; the lower
bound $b\ge1-\lambda^*$ of Proposition~\ref{prop:yokcbsb} (the covering vertex $y^*$ exactly, $\lambda^*$ to $700$ digits; that
$\lambda^*$ is a root of $f_{10}$ is checked numerically to that precision, not symbolically); the data on the family of
$568$ cases preceding Proposition~\ref{prop:prob3} (own exact scan, identical table);
Proposition~\ref{prop:prob3} (own arithmetic over $\Q(\sqrt2)$, own
scenarios, sections and output classes; all $2047$ subsets of $T$).
\item \emph{Reproduced independently:} Theorem~\ref{thm:yokcbs} (own construction of the scenario over $\Q(\sqrt5)$; own
complete enumeration of $\mathbb P^8(\F_{11})$, the same $3\,787\,620$ candidates; own symmetry group of order $480$ and the same
$16\,114$ orbits; own refutation of all orbit representatives modulo $1009$, and of a sample of $49\,838$ candidates without
using the symmetry).
\item \emph{Reproduced independently in floating point with an explicit a~priori error bound (not in rational arithmetic):}
the upper bound $b\le1-1/9437184$ of Proposition~\ref{prop:yokcbsb} (own branch and bound on real pure states in double
precision).
\item \emph{Numerically reproduced independently; exact certificates checked by a single implementation:} the strict local
minimum at $\psi_*$ in Proposition~\ref{prop:yokcbsb}, and in Remark~\ref{rem:umbrella} the value $a_\wedge(C_9)$, the Werner
values $\CF(\Pw/3)$ and $a_\wedge=0$ for $n=5,7$.
\end{itemize}

\section{Discussion}\label{sec:discussion}
\paragraph{Infima versus suprema.} The proof of Theorem~\ref{thm:prodlaw} explains the dichotomy of
Table~\ref{tab:dichotomy}. The quantity $1-a$ is a min--max: a minimum over coverings of the largest eigenvalue of $W_y$.
Coverings of the factors multiply to coverings of the product, and the largest eigenvalue of a tensor product of positive
operators is the product of the largest eigenvalues; so the operator side factorises, and the product states that attain the
factor optima attain the product optimum. The quantity $b$ is a max--min: a maximum over states of the smallest value of
$\tr(\rho W_y)$. Here the optimal coverings of the product need not be products, and the states that make all of them small
at once are entangled: in the planar singlet of KCBS\,$\otimes$\,KCBS, every product assignment is excluded by an event of
probability zero (Theorem~\ref{thm:classes}), although for each factor alone some assignment survives on every state. The
same asymmetry reappears for noise thresholds: $\etaa$ is an infimum over states and is multiplicative under local noise,
while $\etab$ is a supremum and is attained on entangled states (Section~\ref{sec:etab}).

\paragraph{The role of locality of the noise.} Theorem~\ref{thm:prodlaw} uses only that the noisy product model is the model
of a product of noisy realisations. Joint noise on the pair outcomes is not of this form, and Proposition~\ref{prop:joint} shows
that the product law then fails already for the simplest state-independent pair; Remark~\ref{rem:noisedep} shows that even the
maximum rule for product states fails under $\Jbits$. Noise acting on the state as a channel is local in another sense, but for
state-independent sets it has no threshold at all (Remark~\ref{rem:statenoise}). For this reason we regard local measurement
noise ($\Lbits$) as the natural convention for products, and we label every value by its noise model.

\paragraph{Strong contextuality as an all-or-nothing resource.} Strong contextuality of a product is decided by supports, so
it is a combinatorial property of the realisation: of the classes in which coincident events vanish
(Theorem~\ref{thm:classes}) or of shared outputs on the antisymmetric subspace (Theorem~\ref{thm:wedge}). This makes exhaustive
searches possible (Theorems~\ref{thm:ten} and~\ref{thm:yokcbs}) but also makes the answer fragile: it holds for the regular
pentagon and a single orbit of ten states, fails for all planar singlets of $C_n\otimes C_n$ with $7\le n\le15$ and for all
states of $C_5\otimes C_7$, $C_7\otimes C_7$ and $C_5\otimes C_9$, fails for Yu--Oh\,$\otimes$\,KCBS,
and on the antisymmetric subspace depends on the pair of sets and not only on the two factors separately
(Proposition~\ref{prop:wedgelimits}). Proposition~\ref{prop:yokcbsb} shows that Yu--Oh\,$\otimes$\,KCBS nevertheless comes within
$3\cdot10^{-4}$ of strong contextuality.

\paragraph{What is and what is not new.} The product law on product states \cite[Thm.~2]{AbramskyBarbosaMansfield2017}, the
duality and eigenvalue arguments (Lemmas~\ref{lem:exchange}, \ref{lem:real}), the symmetry reduction
(Proposition~\ref{prop:sector}(a)) and the joint-measurability law (Remark~\ref{rem:jm}) are known in essence and are included
for completeness. The extension of the product law to all states (Theorem~\ref{thm:prodlaw}) and the lemma of
Theorem~\ref{thm:wedge}(b) are, to our knowledge, new, as is the example of Proposition~\ref{prop:wedgelimits}(c), which shows that for two
different sets the common rays do not decide strong contextuality on $\wedge^2\C^3$.
The remaining statements are new exact values or classifications obtained by standard methods. The existence
of a KS-contextual but Bell-local window is known as a phenomenon \cite{Cabello2010,Yang2026}; only its exact position is ours.

\section{Open problems}\label{sec:open}
\begin{problem}
Is $b(\text{Yu--Oh}\otimes\text{KCBS})=1-\lambda^*$? Proposition~\ref{prop:yokcbsb} shows that $\psi_*$ is a strict local
minimum of $\NCF$ among real states and that numerical optimisation agrees; a global certificate is missing.
\end{problem}
\begin{problem}
Does $\CF(I/d)>1-3/d$ suffice for strong contextuality of $S\otimes S$ on $\wedge^2\C^d$? For $d=3$ this is
Theorem~\ref{thm:wedge}(a); for $d=4$ no exception was found among $1500$ subsets of Peres-24 (data only), and the 17 rays of
Proposition~\ref{prop:outside}(c) are tight.
\end{problem}

\begin{problem}
\label{prob:h2p}
Let $S_1,S_2\subset\C^3$ be colourable, $T=S_1\cap S_2$, and $O$, $O_T$ as in Section~\ref{sec:act}.
Is $S_1\otimes S_2$ strongly contextual on $\wedge^2\C^3$ if and only if
either $O_T(g_1|_T)\cap O_T(g_2|_T)\ne\emptyset$ for all noncontextual sections $g_1$ of $S_1$ and $g_2$ of $S_2$, or
$S_1$ and $S_2$ have a common forced class? Both conditions are sufficient (by the argument in the proof of
Proposition~\ref{prop:prob3}); if one factor is a Kochen--Specker set, strong contextuality is automatic.
\end{problem}
\begin{problem}
What are the graded status and the noise thresholds of Hesse-21\,$\otimes$\,Hesse-21, and of products of more than two
factors beyond the infimal quantities covered by Theorem~\ref{thm:prodlaw}?
\end{problem}
\begin{problem}
Is there a general formula for $a^J(\eta)$ and $\etaa^J$ under joint noise $\Jbits$, replacing Theorem~\ref{thm:prodlaw}
(Proposition~\ref{prop:joint} is one instance)?
\end{problem}
Questions about $\etab$ of products of cycles (whether $\etab(C_5\otimes C_5)$, which lies in $[\Phi,0.3695627]$, equals $\Phi$;
the regimes for large cycles) are treated in \cite{Postanovsky2026P4}.

\section*{Code and data availability}
Computations were carried out with Python (SymPy, NumPy, SciPy/HiGHS, python-flint) and Lean~4 with Mathlib.
The Lean library is available as release~1.3.0 \cite{SigmaStarLean}. The checkers and certificates of
Appendix~\ref{app:scripts} are distributed under the Apache-2.0 licence as a separate data archive (version~1.0.0, \DataDOI). The companion paper
\cite{Postanovsky2026P4}: \PFourDOI.

\appendix
\section{Certificates and checkers}\label{app:scripts}
\paragraph{Formats.} Certificates are JSON files. A \emph{dual certificate} lists a covering vector $y$ (rational, or with
entries in an explicit number field $\Q(\alpha)$ given by a minimal polynomial and an isolating interval); the checker verifies
$\sum_cy(c,g|_c)\ge1$ for every global assignment $g$ (by enumeration, or by an exact maximisation over assignments) and
evaluates $\langle y,e\rangle$ exactly. A \emph{primal certificate} lists global assignments with weights; the checker
verifies that their restrictions are dominated by the model context by context. Thresholds are certified by a dual at
$\eta^*-0$ and a primal at $\eta^*$ (or by a piecewise family of both), with $\eta^*$ given by its minimal polynomial.
Search certificates (Theorems~\ref{thm:ten}, \ref{thm:yokcbs}, Proposition~\ref{prop:yokcbsb}) are the complete exact searches;
they use only the implication ``nonzero modulo $p$ $\Rightarrow$ nonzero'' and exact integer arithmetic, and are verified by
rerunning them. Strict inequalities between algebraic numbers are decided by exact arithmetic or by rigorous ball
arithmetic (\texttt{arb} via python-flint).

\paragraph{Checkers.} Every checker prints lines \texttt{PASS}/\texttt{FAIL} and ends with \texttt{ALL PASS} (exit code $0$).
Times and peak memory refer to one run on Windows~11, CPython~3.13, one thread. The folders listed below are
subfolders of \texttt{paper3/scripts/} in the data archive (\DataDOI).

{\small
\begin{longtable}{@{}p{0.34\textwidth}p{0.38\textwidth}r r@{}}
\toprule
folder / script & statement & time & memory \\
\midrule
\endhead
\texttt{kcbs2\_singlet\_local\_noise} & Prop.~\ref{prop:singlet} & 3\,s & 66\,MB \\
\texttt{yoxyo\_wedge\_threshold} & Prop.~\ref{prop:werner}(a,b), \ref{prop:sector}(b) & 8\,s & 133\,MB \\
\texttt{z16xz16\_wedge\_threshold} & Prop.~\ref{prop:werner}(c) & 50\,s & 2217\,MB \\
\texttt{cycle\_pairs\_planar\_singlets} & Thm.~\ref{thm:ten}(a), $k(n)$ & 2\,s & 32\,MB \\
\texttt{kcbs2\_star\_all\_states} & Thm.~\ref{thm:ten}(b) & 107\,s & 29\,MB \\
\texttt{cycle\_products\_no\_star} & Thm.~\ref{thm:ten}(c) & 3\,min--37\,min & 268\,MB \\
\texttt{yoxkcbs\_min\_cf} & Prop.~\ref{prop:yokcbs} & 0\,s & 14\,MB \\
\texttt{yoxkcbs\_no\_star} & Thm.~\ref{thm:yokcbs}, lower bound of Prop.~\ref{prop:yokcbsb} & 5\,min & 962\,MB \\
\texttt{yoxkcbs\_b\_bounds} & Prop.~\ref{prop:yokcbsb} (local minimum; upper bound: six halves, 11--17\,min each) & 4\,s & 2.1\,GB \\
\texttt{yoxyo\_entangled\_states} & Rem.~\ref{rem:argmin}, Prop.~\ref{prop:outside}(a) & 7\,s & 350\,MB \\
\texttt{yoxyo\_symmetric\_sector} & Rem.~\ref{rem:argmin}, Prop.~\ref{prop:yosym} & 0\,s & 12\,MB \\
\texttt{yoxz16\_wedge} & Prop.~\ref{prop:wedgelimits}(a) & 5\,s & 14\,MB \\
\texttt{peres17\_pair\_wedge} & Prop.~\ref{prop:outside}(c) & 14\,s & 18\,MB \\
\texttt{umbrella\_cycles\_wedge} & Rem.~\ref{rem:umbrella}, Prop.~\ref{prop:wedgelimits}(b) & 29\,s & 86\,MB \\
\texttt{h2\_converse} & Prop.~\ref{prop:wedgelimits}(c), the $568$ cases before Prop.~\ref{prop:prob3} & 52\,s; 4\,min & 32\,MB \\
\texttt{problem3} & Prop.~\ref{prop:prob3}$^{*}$ & 2\,s & 15\,MB \\
\texttt{kcbs2\_bell\_white\_noise} & Prop.~\ref{prop:window}(a), Bell part & 3\,s & 24\,MB \\
\texttt{noise\_conventions} & Prop.~\ref{prop:window}, Rem.~\ref{rem:statenoise} & 36\,s & 99\,MB \\
\texttt{c5c7\_singlet} & Prop.~\ref{prop:outside}(b) & 1\,s & 15\,MB \\
\texttt{yoxyo\_joint\_noise} & Prop.~\ref{prop:joint} & 18\,s & 324\,MB \\
\texttt{single\_cycle\_eta\_b} & $\etab(C_n)$ used in Section~\ref{sec:etab} & 35\,s & 24\,MB \\
\bottomrule
\end{longtable}
}
$^{*}$\,\texttt{verify\_ce.py} prints the computed data, rewrites \texttt{cert\_ce.json} and compares it byte for byte
with the archived reference \texttt{cert\_ce.ref.json}.
The values quoted in Section~\ref{sec:etab} are certified in \cite{Postanovsky2026P4} and not here. The full $n=7$ search of \texttt{kcbs2\_star\_all\_states}
(about $2.2$ hours) was not rerun for the timing table; Theorem~\ref{thm:ten}(c) for $(7,7)$ is independently covered by
\texttt{cycle\_products\_no\_star}.

\paragraph{Noise conventions (formulas).} For a cycle context $\{v_i,v_{i+1}\}$ with bit outcomes $(s_i,s_{i+1})$, $\Lbits$ maps
the effects $E_{s}$ to $(1-\eta)E_s+(\eta/4)I$ for all four $s\in\{0,1\}^2$; for the Yu--Oh set the uniform distribution is
over the bit strings of the context. On a product the noisy effects are $E^\eta_s\otimes F^\eta_{s'}$. $\Lthree$ replaces the
state $\rho$ by $(D_\eta\otimes D_\eta)(\rho)$; $\Sst$ by $(1-\eta)\rho+\eta I/9$; $\Jbits$ replaces the model $e$ of the pair by
$(1-\eta)e+\eta\,2^{-(|c|+|c'|)}$. For the KCBS planar singlet, $\Sst$ and the joint noise on the $3\times3$ outcomes coincide;
$\Lthree$ differs from $\Sst$ by cross terms because the marginals of the singlet are not maximally mixed; $\Lbits$ is not a
noise on the state at all, since the impossible outcome $11$ receives weight.

\bibliographystyle{unsrt}
\bibliography{refs}
\end{document}